\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert_2}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator*{\argmin}{arg\,min}

\title{Gaussian fluctuations of the number of distinct leaders
in a random recursive tree}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In a random recursive tree, the leader is the vertex with the most
children, with ties resolved in favor of the first vertex to attain
that count. We prove that the number of distinct leaders seen through
size \(n\) has mean \(a\ln n+O(1)\), variance
\(\sigma^2\ln n+O(\sqrt{\ln n})\), and Gaussian fluctuations, with
\(a,\sigma^2>0\). We couple the first vertices to reach successive
degrees to the minimizing particles in a stationary Poisson system.
The probability of disagreement decays exponentially in the degree.
Counting each particle at its last minimum gives a stationary sequence
whose mean and covariance sum determine the two constants. We prove
strict positivity of the covariance sum by conditioning on the particle
positions at even levels. Both constants admit exponentially accurate
approximations from finitely many levels.
\end{abstract}

\section{Introduction}

Start with vertex \(1\). Given the tree on \(\{1,\ldots,m\}\), attach
vertex \(m+1\) to a uniformly chosen vertex of the tree, independently
of the previous choices. The degree of a vertex is its number of children.
Write \(M(n)\) for the maximum degree at size \(n\). Among the vertices
of degree \(M(n)\), let \(L_n\) be the one that first attained this
degree, with \(L_1=1\). We study
\[
  D_n=\bigl|\{L_1,\ldots,L_n\}\bigr|.
\]
A vertex can lose the lead and regain it several times. Each return
contributes a lead change but leaves \(D_n\) unchanged.

Godr\`eche, Grandclaude and Luck
\cite[Section~2.5]{GodrecheGrandclaudeLuck} predicted logarithmic growth
of \(\E D_n\) for uniform attachment and reported a fitted coefficient
of approximately \(0.29\). In their Case~B every degree exceeds the
corresponding child count by one, so the two conventions give the same
leaders at all sizes. Our main result proves the logarithmic law with
bounded error and gives the order and limiting distribution of the
fluctuations.

The scale of the maximum degree is well understood. Devroye and Lu
\cite{DevroyeLu} proved that \(M(n)/\log_2 n\to1\) almost surely.
Goh and Schmutz \cite{GohSchmutz} studied the limiting distribution
of the centered maximum along subsequences, and Addario-Berry and
Eslava \cite{AddarioBerryEslava} obtained Poisson limits for the counts
of vertices at high degrees, subject to lattice effects. Coll Josifov,
Devroye and Lugosi \cite{CollJosifovDevroyeLugosi} study vertex ranks
and persistence for several centrality measures, including degree.
For \(D_n\) we need to follow the identities of the extreme vertices
across the entire growth history.

The tie rule gives a convenient way to index this history. Let \(I_k\)
be the first vertex to acquire \(k\) children, with \(I_0=1\).
While the maximum degree equals \(k\), every vertex that catches up
with \(I_k\) loses the tie. Since the maximum increases in unit steps,
\begin{equation}\label{eq:history}
  D_n=\bigl|\{I_0,\ldots,I_{M(n)}\}\bigr|.
\end{equation}
We will approximate this sequence of vertices on a single probability
space, with an error bound summable over all degrees.

\subsection{The constants and the main result}

Write \(h=\ln 2\). All logarithms without an indicated base are natural,
and exponential distributions are parametrized by rate.
Let \(X_1<X_2<\cdots\) be the points of a Poisson process on \(\R\)
with intensity \(\mu(dx)=e^x\,dx\). Independently of these points,
take independent rate-one exponentials \(E_{i,r}\), \(i,r\ge1\).
For \(k\ge0\), put
\begin{equation}\label{eq:particles}
  S_i(k)=\sum_{r=1}^k E_{i,r},\qquad
  Y_i(k)=X_i+S_i(k)-kh,\qquad
  J_k=\argmin_{i\ge1} Y_i(k).
\end{equation}
We call the minimizing particle the winner at level \(k\).
The minima are almost surely unique. The partition of the levels into
classes with the same winner is stationary, as we show in
Section~\ref{sec:particles}. The numerical labels themselves depend on
the ordering at level zero. Define
\begin{equation}\label{eq:last}
  A_k=\ind\{J_k\ne J_\ell\text{ for all }\ell>k\},\qquad
  q=\E A_0,\qquad \gamma_r=\Cov(A_0,A_r).
\end{equation}

\begin{theorem}\label{thm:main}
For the random recursive tree with the tie rule above, let
\begin{equation}\label{eq:constants}
  a=\frac{q}{h},\qquad
  v=\Var(A_0)+2\sum_{r=1}^{\infty}\gamma_r,\qquad
  \sigma^2=\frac{v}{h}.
\end{equation}
The series converges absolutely, \(0<a\le (1-h)/h\), and
\(0<\sigma^2<\infty\). As \(n\to\infty\),
\begin{align}
  \E D_n &= a\ln n+O(1),\label{eq:mean}\\
  \Var(D_n) &= \sigma^2\ln n+O(\sqrt{\ln n}),\label{eq:variance}\\
  \frac{D_n-a\ln n}{\sqrt{\sigma^2\ln n}}
    &\ \Longrightarrow\ N(0,1).\label{eq:clt}
\end{align}
For every integer \(b\ge1\), the law of the equality pattern of
\(J_0,\ldots,J_{2b}\) determines approximations to \(a\) and
\(\sigma^2\) with errors at most \(C(1+b)e^{-cb}\) for some
\(C,c>0\). Proposition~\ref{prop:windows} gives explicit formulas.
\end{theorem}

\subsection{Outline of the proof}

In a continuous-time embedding, vertex \(i\) is born at time \(B_i\)
and acquires its \(k\)th child at time \(B_i+S_i(k)\). Thus \(I_k\)
minimizes \(B_i+S_i(k)\) over \(i\), just as \(J_k\) minimizes
\(X_i+S_i(k)\).
The birth times \(B_i\) and the particle positions \(X_i\) are both
close to \(\ln i\), up to a common random shift for the birth times.
The approximation improves with \(i\). We show in
Section~\ref{sec:coupling} that, except with exponentially small
probability in \(k\), both minimizers have indices at least
\(e^{\alpha k}\) for some \(\alpha>0\). The gap between the two lowest
particle positions then controls the effect of replacing \(B_i\) by
\(X_i\). For the particle count \(R_m=|\{J_0,\ldots,J_{m-1}\}|\),
the resulting coupling and a bound on the random endpoint in
\eqref{eq:history} give
\[
  \sup_{n\ge1}\norm{D_n-R_{m_n}}<\infty,\qquad
  m_n=1+\lfloor(\ln n)/h\rfloor.
\]

To analyze \(R_m\), count a particle at its last win in the interval.
Section~\ref{sec:dependence} shows that replacing these last wins
by last wins over the entire future costs a bounded error in \(L^2\).
A bound on paths that approach the minimum at widely separated levels
also gives exponential mixing of the \(A_k\). This yields a central
limit theorem, but the covariance sum could in principle vanish.
In Section~\ref{sec:positive} we use the randomness remaining at odd
levels after conditioning on all intervening even levels to give a
linear lower bound on \(\Var(R_m)\). Section~\ref{sec:conclusion}
transfers the estimates to the tree. Section~\ref{sec:windows} gives
the finite-window formulas and an exact sampling procedure for the
required winner pattern.

Throughout, \(\norm{Z}=(\E |Z|^2)^{1/2}\), and \(C,c\) denote positive
constants that may change from line to line.

\section{The stationary Poisson system}\label{sec:particles}

The centering in \eqref{eq:particles} satisfies
\(\E e^{-(E_{1,1}-h)}=1\), which preserves the intensity \(e^x\,dx\)
under one step. We need the law of the whole path collection viewed
from any level. The construction below is a discrete-time instance of
the stationary particle systems studied by Engelke and Kabluchko
\cite{EngelkeKabluchko}, with minima in place of maxima.
In the terminology of extreme value theory, equality of the winners
at several levels is an event of concurrence
\cite{DombryRibatetStoev}.

Extend the paths to negative levels by taking independent rate-two
exponentials \(F_{i,s}\), independent of the preceding variables, and
setting
\[
  Y_i(-r)=X_i+\sum_{s=1}^r(h-F_{i,s}),\qquad r\ge1.
\]
At every \(t\in\Z\), write \(H_t\) for the minimum position,
\(J_t\) for its label, and \(G_t\) for the distance from the minimum
to the second smallest position. Extend \(A_t\) by \eqref{eq:last}.

\begin{lemma}\label{lem:stationary}
The unordered collection of paths is a stationary Poisson process on
\(\R^{\Z}\) under integer time shifts. At each level the positions form
a Poisson process with intensity \(\mu\). Conditional on these positions,
the paths ordered at that level have independent pasts and futures,
with the same laws for the increments as at zero. For \(z\in\R\)
and \(u\ge0\),
\begin{equation}\label{eq:marginals}
  \Prob(H_t>z)=e^{-e^z},\qquad
  \Prob(G_t\le u)=1-e^{-u}.
\end{equation}
\end{lemma}

\begin{proof}
Mark each point at zero by its path. By independent Poisson marking,
the resulting process has intensity \(\nu\) given by integrating the
path law started from \(x\) against \(\mu(dx)\). Indeed, on a set of
finite positive intensity, conditional on the number of points, their
locations are independent with the normalized intensity law. Splitting
these points according to their marks gives independent Poisson counts
on disjoint marked sets. Exhaustion extends this argument to the
present intensity.

Let \(P\) and \(Q\) be the transition kernels for a step forward and
a step backward, respectively. Since \(2e^{-2h}=e^{-h}\),
\begin{align*}
 \mu(dx)P(x,dy)
   &=e^x e^{-(y-x+h)}\ind\{y\ge x-h\}\,dx\,dy\\
   &=e^y\,2e^{-2(y+h-x)}\ind\{x\le y+h\}\,dy\,dx
     =\mu(dy)Q(y,dx).
\end{align*}
This identity moves the starting level in the factorization of \(\nu\)
by one step in either direction. On each integer interval \([s,t]\)
the projected intensity is therefore
\[
  \mu(dx_s)\prod_{r=s}^{t-1}P(x_r,dx_{r+1}),
\]
and it factors into backward and forward transitions about any level
of the interval. These projections determine \(\nu\), by restriction
to the finite-measure sets \(\{Y(0)\le j\}\) for the coordinate path
\(Y\) and passage to \(j\to\infty\). This proves stationarity and,
by marking at the chosen level, the conditional description.

Exponentiating the positions at level \(t\) gives a rate-one Poisson
process on \((0,\infty)\). Its first two points have the form
\(U,U+V\) for independent rate-one exponentials \(U,V\).
Thus the minima exist and are unique simultaneously at all integer
levels almost surely. We have \(H_t=\ln U\) in law and
\[
  \Prob(G_t>u)=\E e^{-(e^u-1)U}=e^{-u},
\]
which proves \eqref{eq:marginals}.
\end{proof}

In particular the winner partition and the sequence \((A_t)_{t\in\Z}\)
are stationary. We will use the uniform bound
\begin{equation}\label{eq:Htail}
  \Prob(|H_t|\ge u)\le e^{-u}+e^{-e^u},\qquad u\ge0.
\end{equation}

\begin{lemma}\label{lem:one}
We have \(\Prob(J_0=J_1)=h\), and hence \(q\le1-h\).
\end{lemma}

\begin{proof}
In exponentiated coordinates a point \(z\) moves to \(z/W\), up to a
common factor, where \(W=e^{-E_{i,1}}\) is uniform on \((0,1)\).
Given the first point \(z\) and its mark \(w\), the points above \(z\)
form a fresh rate-one process. The number that overtake the first point
is Poisson with mean
\[
  \int_z^{z/w}(1-yw/z)\,dy=\frac{z(1-w)^2}{2w}.
\]
Averaging the probability of no overtaking first against the density
\(e^{-z}\) of the initial minimum in these coordinates and then over
\(w\) gives
\[
  \Prob(J_0=J_1)=\int_0^1\frac{2w}{1+w^2}\,dw=\ln 2.
\]
The event \(A_0=1\) requires \(J_0\ne J_1\).
\end{proof}

\section{Coupling the tree to the particles}\label{sec:coupling}

Use the exponential array in \eqref{eq:particles} to grow the tree
in continuous time. Vertex \(1\) is born at \(B_1=0\). Starting at
its birth time \(B_i\), vertex \(i\) gives birth at successive waiting
times \(E_{i,1},E_{i,2},\ldots\). Label the vertices in order of birth.
Given the history through size \(j\), the \(j\) residual clocks are
independent rate-one exponentials. Indeed, their minimum has rate
\(j\) and its index is independently uniform. By memorylessness the
other residuals remain independent rate-one exponentials, and the
parent and newborn start fresh clocks. Induction proves the claim,
the recursive tree law, and the representation
\begin{equation}\label{eq:birth}
  B_i=\sum_{j<i}\frac{\xi_j}{j},
\end{equation}
where the \(\xi_j\) are independent rate-one exponentials. The
\(\xi_j\) are functions of the array of vertex clocks.

\subsection{Comparing the starting positions}

The following estimates serve two purposes. A bound uniform over all
indices localizes the maximum degree, and a sharper bound on large
indices allows us to identify the winning vertex.

\begin{lemma}\label{lem:starts}
There is an almost surely finite variable \(W\) such that
\(B_i-\ln i\to W\) almost surely. Put
\[
  K_B=\sup_{i\ge1}|B_i-\ln i|,\qquad
  K_X=\sup_{i\ge1}|X_i-\ln i|,\qquad K=K_B+K_X.
\]
Then \(\Prob(K>z)\le Ce^{-cz}\) for \(z\ge0\), and for all integers
\(N\ge1\),
\begin{equation}\label{eq:alignment}
  \Prob\left(\sup_{i\ge N}|B_i-W-X_i|>4N^{-1/4}\right)
    \le Ce^{-cN^{1/4}}.
\end{equation}
\end{lemma}

\begin{proof}
Using \eqref{eq:birth}, decompose \(B_i-\ln i=M_i+d_i\), where
\[
  M_i=\sum_{j<i}\frac{\xi_j-1}{j},\qquad
  d_i=\sum_{j<i}\left(\frac1j-\ln(1+1/j)\right).
\]
The summands of \(d_i\) lie between \(0\) and \(1/(2j^2)\), so
\(0\le d_\infty-d_i\le1/i\). For \(|\theta|\le N/2\) and \(i\ge N\),
\begin{align*}
 \ln\E e^{\theta(M_i-M_N)}
  &=\sum_{j=N}^{i-1}\left(-\theta/j-\ln(1-\theta/j)\right)\\
  &\le 2\theta^2\sum_{j=N}^{\infty}j^{-2}\le 4\theta^2/N.
\end{align*}
For \(\theta=\pm\sqrt N/2\), the exponentials on the left are
nonnegative submartingales with expectations at most \(e\).
Applying the maximal inequality up to a finite horizon and then
letting the horizon tend to infinity gives
\begin{equation}\label{eq:martingale}
 \Prob\left(\sup_{i\ge N}|M_i-M_N|>z\right)
 \le 2e^{1-\sqrt N z/2}.
\end{equation}
Taking \(N=1\) gives the desired tail for \(K_B\). For \(z=N^{-1/4}\)
the bound is summable in \(N\). Thus \((M_i)\) is almost surely
Cauchy by the Borel--Cantelli lemma. Set \(W=M_\infty+d_\infty\).
Outside the event in \eqref{eq:martingale} with this choice of \(z\),
\[
 \sup_{i\ge N}|B_i-\ln i-W|\le 2N^{-1/4}+1/N
\]
almost surely. In particular \(B_i\to\infty\), ruling out explosion.

For the other starting positions, \(e^{X_i}\) is a sum of \(i\)
independent rate-one exponentials. Write
\(\mathcal I(x)=x-1-\ln x\) for \(x>0\). The exponential Markov
inequality with parameter \(1-1/x\) bounds the upper tail at \(ix\)
for \(x>1\), and the lower tail there for \(0<x<1\), by
\(e^{-i\mathcal I(x)}\). For \(z>0\),
\[
  \mathcal I(e^z)\ge\mathcal I(e^{-z})=e^{-z}-1+z
  \ge c\min(z^2,z),
\]
by the behavior at zero and infinity and positivity in between. Hence
\[
 \Prob\left(\sup_{i\ge N}|X_i-\ln i|>z\right)
 \le 2\sum_{i\ge N}e^{-ci\min(z^2,z)}.
\]
For \(N=1\) and \(z\ge1\) this gives an exponential tail for \(K_X\).
For \(z=N^{-1/4}\) it gives \(C\sqrt N e^{-c\sqrt N}\).
Combining the two estimates proves the lemma.
\end{proof}

\subsection{Agreement of the winners}

Let \(\tau_k\) be the time when the maximum degree first reaches \(k\).
The construction gives
\begin{equation}\label{eq:treescores}
  \tau_k=\min_{i\ge1}\{B_i+S_i(k)\},\qquad
  I_k=\argmin_{i\ge1}\{B_i+S_i(k)\}.
\end{equation}
The minima are attained since \(B_i\to\infty\). For \(k\ge1\) the
times being compared are actual births, which are distinct almost
surely by the exponential races. For \(k=0\) we have \(\tau_0=0\)
and \(I_0=1=J_0\). Write
\[
  \widehat\tau_k=\min_{i\ge1}\{X_i+S_i(k)\}=kh+H_k.
\]
Since the clocks in \eqref{eq:treescores} and \eqref{eq:particles}
are the same, we have the simultaneous bound
\begin{equation}\label{eq:rough}
  |\tau_k-\widehat\tau_k|\le\sup_{i\ge1}|B_i-X_i|\le K
  \qquad(k\ge0).
\end{equation}

\begin{proposition}\label{prop:agreement}
For all \(k\ge1\),
\[
  \Prob(I_k\ne J_k)\le Ce^{-ck}.
\]
In particular, the total number of disagreements belongs to \(L^2\).
\end{proposition}

\begin{proof}
Fix \(\varepsilon>0\) so small that \(x=h+4\varepsilon<1\). Choose
\(0<\alpha<\mathcal I(x)\) and let \(N=\lceil e^{\alpha k}\rceil\).
Consider the event
\[
  K\le\varepsilon k,\qquad H_k\le\varepsilon k,\qquad
  S_i(k)>xk\quad\text{for all }i<N.
\]
Its complement has probability at most \(Ce^{-ck}\).
Indeed, Lemma~\ref{lem:starts} and \eqref{eq:Htail} handle the first
two conditions, and the gamma lower tail in the proof of that lemma
bounds the last failure probability by
\((N-1)e^{-k\mathcal I(x)}\).

On this event \(\widehat\tau_k\le(h+\varepsilon)k\), and
\(\tau_k\le(h+2\varepsilon)k\) by \eqref{eq:rough}. For \(i<N\),
however,
\[
  B_i+S_i(k)>xk,\qquad X_i+S_i(k)>(x-\varepsilon)k,
\]
since \(B_i\ge0\) and \(X_i\ge-K_X\). Both winners therefore have
index at least \(N\).

On these remaining indices, subtract \(W\) from all tree times.
Outside the event in \eqref{eq:alignment}, each resulting time differs
from its particle counterpart by at most \(4N^{-1/4}\). Thus the
minimizers agree if \(G_k>8N^{-1/4}\). By \eqref{eq:marginals} and
a union bound,
\[
  \Prob(I_k\ne J_k)\le
  Ce^{-ck}+Ce^{-cN^{1/4}}+8N^{-1/4}\le C'e^{-c'k}.
\]
This comparison requires no independence between the gap and the
errors in the starting positions. Finally, Minkowski's inequality
for finite sums and monotone convergence give
\[
  \norm{\sum_{k\ge0}\ind\{I_k\ne J_k\}}
  \le \sum_{k\ge1}\Prob(I_k\ne J_k)^{1/2}<\infty.
\]
\end{proof}

\subsection{The terminal degree}

\begin{lemma}\label{lem:endpoint}
For \(m_n=1+\lfloor(\ln n)/h\rfloor\) and every integer \(r\ge1\),
\[
  \Prob(|M(n)+1-m_n|\ge r)\le Ce^{-cr}
\]
uniformly in \(n\). Consequently,
\begin{equation}\label{eq:transfer}
  \sup_{n\ge1}\norm{D_n-R_{m_n}}<\infty.
\end{equation}
\end{lemma}

\begin{proof}
For deterministic \(k\ge1\), \eqref{eq:rough} gives
\[
  |(\tau_k-B_n)-(kh-\ln n)|\le 2K+|H_k|.
\]
The right side has an exponential tail uniformly in \(k\) by
Lemma~\ref{lem:starts} and \eqref{eq:Htail}. Since
\(M(n)\ge k\) exactly when \(\tau_k\le B_n\), we obtain
\[
 \Prob\bigl(\ind\{M(n)\ge k\}\ne\ind\{kh\le\ln n\}\bigr)
 \le Ce^{-c|kh-\ln n|}.
\]
An excess of at least \(r\) over \(m_n-1\) forces disagreement at
\(k=m_n-1+r\). A deficit of at least \(r\) forces disagreement at
\(k=m_n-r\) and is impossible if \(r\ge m_n\). In both possible
cases \(|kh-\ln n|\ge(r-1)h\), proving the tail assertion.

Replacing, adding or deleting one entry changes a distinct count by
at most one. By \eqref{eq:history},
\[
  |D_n-R_{m_n}|
   \le \sum_{k\ge0}\ind\{I_k\ne J_k\}+|M(n)+1-m_n|.
\]
The tail bound and Proposition~\ref{prop:agreement} now give
\eqref{eq:transfer}.
\end{proof}

\section{Last visits and Gaussian fluctuations}\label{sec:dependence}

For \(i\in\Z\) and an integer \(b\ge0\), define
\[
  A_i^{[b]}=\ind\{J_i\ne J_{i+\ell}\text{ for }1\le\ell\le b\},
  \qquad A_i^{[0]}=1.
\]
We first bound the probability that a particle returns to the minimum
after a long interval. We then separate two families of last-visit
indicators by estimating the intensity of paths that could determine
minima in both families. This use of Poisson restrictions is related
to mixing estimates for max-infinitely divisible fields
\cite{DombryEyiMinko}. Here the functions of interest compare path
identities, and the indicators on the left of a gap can depend on
winners arbitrarily far to its right.

\subsection{Returns to the minimum}

\begin{lemma}\label{lem:returns}
For \(s<t\) in \(\Z\) and \(b\ge0\),
\begin{equation}\label{eq:return}
  \Prob(J_s=J_t)\le Ce^{-c(t-s)},\qquad
  \eta_b:=\Prob(A_0^{[b]}\ne A_0)\le Ce^{-cb}.
\end{equation}
\end{lemma}

\begin{proof}
Put
\[
  \rho=\E e^{-(E_{1,1}-h)/2}=\frac{2\sqrt{2}}{3}<1,\qquad
  \lambda=-\ln\rho.
\]
For \(x,y\in\R\), let \(Z\) have the law of the sum of \(t-s\)
independent forward increments. Integrating out the position at \(s\)
in the path intensity of Lemma~\ref{lem:stationary} gives
\begin{align}
  \nu\{Y(s)\le x,\ Y(t)\le y\}
    &=\E\exp\bigl(\min\{x,y-Z\}\bigr)\notag\\
    &\le e^{(x+y)/2}e^{-\lambda(t-s)}.\label{eq:overlap}
\end{align}
Take \(x=y=\lambda(t-s)/2\). If the two minima are below their
thresholds and have the same winner, at least one path is counted
in \eqref{eq:overlap}. Hence
\[
  \Prob(J_s=J_t)\le 2\exp\{-e^{\lambda(t-s)/2}\}
                      +e^{-\lambda(t-s)/2}.
\]
A discrepancy between the two indicators at zero requires a return
at some level \(\ell>b\). Summing the first bound over those levels
gives the second.
\end{proof}

\subsection{Dependence between half-lines}

\begin{lemma}\label{lem:mixing}
Let \(d\ge1\) be an integer. If \(f\) and \(g\) are complex measurable
functions of \((A_i)_{i\le0}\) and \((A_j)_{j\ge d}\), respectively,
with \(|f|,|g|\le1\), then
\begin{equation}\label{eq:mixing}
  |\E(fg)-\E f\,\E g|\le Ce^{-cd}.
\end{equation}
\end{lemma}

\begin{proof}
Set \(u=\lfloor d/2\rfloor\) and \(D=d-u\). In \(f\), replace \(A_i\)
by \(A_i^{[u-i]}\) for each \(i\le0\). By stationarity and
\eqref{eq:return}, the probability that any input changes is at most
\(\sum_{i\le0}\eta_{u-i}\le Ce^{-cu}\).
The modified function uses only the equality pattern of the winners
at levels \(i\le u\). The function \(g\) uses only levels \(j\ge d\).

With \(\lambda\) as in the proof of Lemma~\ref{lem:returns}, choose
thresholds increasing with distance from the gap,
\[
  x_i=\frac{\lambda}{2}(D+u-i)\quad(i\le u),\qquad
  y_j=\frac{\lambda}{2}(D+j-d)\quad(j\ge d).
\]
Let \(B\) be the set of paths satisfying \(Y(i)\le x_i\) for some
\(i\le u\), and \(F\) the set satisfying \(Y(j)\le y_j\) for some
\(j\ge d\). By \eqref{eq:marginals}, the probability that any required
minimum exceeds its threshold is at most
\[
  2\sum_{r\ge0}\exp\{-\exp(\lambda(D+r)/2)\}\le Ce^{-cD}.
\]
Outside this event the two functions can be evaluated from the Poisson
restrictions to \(B\) and \(F\), respectively. Within each restriction
one can recognize repeated winners by their paths, without knowing
the labels assigned at level zero. Give the corresponding function
value zero if some level on its side lacks a point below or at the
threshold.

For \(i=u-r\) and \(j=d+s\), the separation is \(D+r+s\).
Using \eqref{eq:overlap} and summing over pairs gives
\begin{align*}
 \nu(B\cap F)
 &\le \sum_{r,s\ge0}
   \exp\left\{\frac{\lambda}{4}(2D+r+s)-\lambda(D+r+s)\right\}\\
 &\le Ce^{-\lambda D/2}.
\end{align*}
In the restriction to \(F\), replace the process on \(B\cap F\)
by an independent copy. The resulting restriction has the same law
as before and is independent of the restriction to \(B\), by Poisson
independence on disjoint sets. A change requires a point in the
intersection in at least one of the two copies, an event of probability
at most \(2\nu(B\cap F)\).

This constructs independent outputs \(f',g'\), bounded by one in
modulus, with
\(\Prob(f\ne f'\text{ or }g\ne g')\le Ce^{-cd}\).
Comparing \(\E(fg)\) with \(\E(f'g')\) and the two products of
expectations proves \eqref{eq:mixing}.
\end{proof}

\subsection{The count on a deterministic interval}

\begin{proposition}\label{prop:particleclt}
Set \(T_m=\sum_{i=0}^{m-1}(A_i-q)\). The series in
\eqref{eq:constants} converges absolutely and \(v\ge0\). We have
\begin{align}
 \sup_{m\ge1}\norm{R_m-mq-T_m}&<\infty,\label{eq:boundary}\\
 \Var(T_m)&=mv+O(1),\label{eq:linearity}\\
 T_m/\sqrt m&\ \Longrightarrow\ N(0,v).\label{eq:particleclt}
\end{align}
Here \(N(0,0)\) denotes the point mass at zero.
\end{proposition}

\begin{proof}
Each particle contributes to \(R_m\) exactly once, at its last win
in the interval. Thus
\[
  R_m=\sum_{i=0}^{m-1}A_i^{[m-1-i]},\qquad
  \norm{R_m-mq-T_m}\le\sum_{b=0}^{m-1}\sqrt{\eta_b}.
\]
Lemma~\ref{lem:returns} proves \eqref{eq:boundary}.
Lemma~\ref{lem:mixing} gives \(|\gamma_r|\le Ce^{-cr}\) for \(r\ge1\),
so \(\sum_{r\ge1}r|\gamma_r|<\infty\). Consequently,
\[
  \Var(T_m)=m\gamma_0+2\sum_{r=1}^{m-1}(m-r)\gamma_r=mv+O(1).
\]
In particular \(v\ge0\). Summing absolute covariances in each row
also gives, for every finite \(I\subset\Z\),
\begin{equation}\label{eq:subset}
  \Var\left(\sum_{i\in I}(A_i-q)\right)\le C|I|.
\end{equation}

We give a blocking proof of \eqref{eq:particleclt}. Take
\(b=\lfloor m^{1/3}\rfloor\), \(s=\lceil(\ln m)^2\rceil\), and
\(p=\lfloor m/(b+s)\rfloor\). Partition the first \(p(b+s)\) indices
into successive groups of length \(b+s\), and retain the first \(b\)
indices of each group. Write \(Z_j\) for the sum of \(A_i-q\) in
retained block \(j\). There are \(ps+m-p(b+s)=o(m)\) discarded
indices, including the final remainder. By \eqref{eq:subset} their
sum divided by \(\sqrt m\) tends to zero in \(L^2\).

For fixed \(\theta\in\R\), split off the last retained block and
apply Lemma~\ref{lem:mixing} across the preceding gap. Iteration and
stationarity give, for all sufficiently large \(m\),
\[
 \left|\E\exp\left(\frac{\mathrm i\theta}{\sqrt m}
                      \sum_{j=1}^p Z_j\right)
       -\left(\E e^{\mathrm i\theta Z_1/\sqrt m}\right)^p\right|
 \le C(p-1)e^{-cs}=o(1).
\]
Here \(\E Z_1=0\), \(\E Z_1^2=bv+O(1)\), and
\(\E|Z_1|^3\le b\E Z_1^2=O(b^2)\). Taylor expansion yields
\[
  \E e^{\mathrm i\theta Z_1/\sqrt m}
    =1-\frac{\theta^2}{2m}\E Z_1^2
       +O_\theta\left(\frac{b^2}{m^{3/2}}\right).
\]
Since \(pb/m\to1\) and \(pb^2/m^{3/2}\to0\), the \(p\)th power
converges to \(e^{-\theta^2v/2}\). The discarded sum changes the
characteristic function by \(o(1)\), which proves the claim by the
continuity theorem.
\end{proof}

\section{Strict positivity of the constants}\label{sec:positive}

We first show that with positive probability the winner at a given
level never wins anywhere else. Such a win contributes one to the
distinct count on every interval containing that level. We use this
fact to test the count against a sum of conditionally independent
variables.

\begin{lemma}\label{lem:isolated}
For \(t\in\Z\) let
\[
  \mathcal U_t=\{J_t\ne J_j\text{ for every }j\in\Z\setminus\{t\}\}.
\]
Then \(\Prob(\mathcal U_0)>0\). In particular \(q>0\).
\end{lemma}

\begin{proof}
Both walks away from level zero have positive drift. Fix
\(0<\delta<\min\{1-h,h-1/2\}\). Choose \(L\) large enough that
\begin{equation}\label{eq:void}
  \sum_{t\in\Z\setminus\{0\}}
  \exp\{-e^L(e^{\delta|t|/2}-1)\}<1,
\end{equation}
which is possible by comparison with a geometric series using
\(e^u-1\ge u\) for \(u\ge0\). Require that exactly one point at zero
lie in \((-\infty,L]\) and that its position \(x\) belong to
\((L-\delta/2,L]\). This event has positive Poisson probability.

The selected path has positive conditional probability of satisfying
\[
  Y(t)\ge x+\delta|t|>z_t:=L+\delta|t|/2
  \quad\text{for every }t\ne0.
\]
To see this, subtract \(\delta\) from each increment of each walk
away from zero. The adjusted means are \(1-h-\delta\) and
\(h-1/2-\delta\). For either walk the partial sums have finite infimum
almost surely by the strong law. Choose \(\epsilon>0\) such that an
adjusted increment is at least \(\epsilon\) with positive probability.
For a sufficiently large integer \(K_0\), require that the first
\(K_0\) adjusted increments all be at least \(\epsilon\) and that all
partial sums of the independent remaining increments be at least
\(-K_0\epsilon\). These two events have positive probability and
ensure nonnegative adjusted partial sums throughout. The two walks
can be treated independently.

Independently of the selected path and the configuration at zero
below \(L\), the paths starting above \(L\) form a Poisson process.
At level \(t\ne0\) their intensity below \(z_t\) is at least
\(e^{z_t}-e^L\), because the paths starting at or below \(L\) have
total intensity \(e^L\). By \eqref{eq:void} the sum of the resulting
void probabilities is less than one. Thus with positive probability
these competitors beat the selected path at every other level.
\end{proof}

\begin{proposition}\label{prop:variance}
The constant \(v\) in \eqref{eq:constants} is strictly positive.
\end{proposition}

\begin{proof}
Fix \(m\ge1\) and put \(R=R_{2m+1}\). Let \(\mathcal G\) be the
sigma-field generated by the labelled positions of all particles at
levels \(0,2,\ldots,2m\). For \(t\in\mathcal O=\{1,3,\ldots,2m-1\}\)
write
\begin{align}
  s_{i,t}&=Y_i(t+1)-Y_i(t-1)+2h=E_{i,t}+E_{i,t+1},\notag\\
  Y_i(t)&=Y_i(t-1)-h+U_{i,t}s_{i,t},\qquad
  U_{i,t}=\frac{E_{i,t}}{s_{i,t}}.\label{eq:bridge}
\end{align}
The even positions give exactly the starting positions and the sums
of the disjoint pairs of exponentials. For each pair the joint density
of the sum \(s\) and fraction \(u\) is \(se^{-s}\) on \(s>0\),
\(0<u<1\). Factorization over finite subfamilies shows that the
\(U_{i,t}\) are independent uniforms, independent of \(\mathcal G\).
In particular, given \(\mathcal G\), the winners at odd levels are
independent.

For \(t\in\mathcal O\), put
\[
  C_t=\ind\{J_t=J_{t-1}\},\qquad
  p_t=\E[C_t\mid\mathcal G],\qquad
  Z=\sum_{t\in\mathcal O}(p_t-C_t).
\]
Conditional independence gives \(\E Z=0\) and \(\E Z^2\le m\).
To compute the covariance of \(R\) with \(Z\), remove level \(t\)
and write
\[
  \mathcal W_t=\{J_j:0\le j\le 2m,\ j\ne t\},\qquad
  F_t=\ind\{J_t\notin\mathcal W_t\},\qquad
  R=|\mathcal W_t|+F_t.
\]
Given \(\mathcal G\), the set \(\mathcal W_t\) is independent of
\(C_t\) by \eqref{eq:bridge}. Also \(C_tF_t=0\), since a repeat of
the preceding winner cannot contribute a new particle. It follows
that
\begin{equation}\label{eq:covid}
  \E[R(p_t-C_t)]=\E[p_tF_t].
\end{equation}

For \(i=J_{t-1}\), the event \(U_{i,t}s_{i,t}<G_{t-1}\) guarantees
\(C_t=1\), because the uncentered increments of all competitors are
nonnegative. Thus
\[
  p_t\ge\min\{1,G_{t-1}/s_{J_{t-1},t}\}>0
  \quad\text{almost surely}.
\]
On \(\mathcal U_t\) we have \(F_t=1\), whence
\[
 \E[p_t F_t]\ge
 \E\left[\min\{1,G_{t-1}/s_{J_{t-1},t}\}\ind_{\mathcal U_t}\right]
 =:\beta>0.
\]
The expectation defining \(\beta\) is positive by
Lemma~\ref{lem:isolated}. It is independent of \(m,t\) since the
integrand is a time shift of the same function of the unordered
paths. Summing \eqref{eq:covid} and applying Cauchy--Schwarz gives
\[
  m\beta\le\Cov(R,Z)\le\sqrt{m\Var(R)}.
\]
Finally, the reverse triangle inequality for centered variables and
\eqref{eq:boundary} imply
\[
 \left|\sqrt{\Var(R_k)}-\sqrt{\Var(T_k)}\right|
 \le\norm{R_k-kq-T_k}\le C.
\]
Hence \(\Var(R_k)/k\to v\) by \eqref{eq:linearity}. Taking
\(k=2m+1\) yields \(v\ge\beta^2/2>0\).
\end{proof}

\section{Transfer to the random recursive tree}\label{sec:conclusion}

\begin{proof}[Proof of Theorem~\ref{thm:main}, apart from the finite-window assertion]
Lemma~\ref{lem:one} and Lemma~\ref{lem:isolated} give
\(0<q\le1-h\). Propositions~\ref{prop:particleclt} and
\ref{prop:variance} establish absolute convergence and \(0<v<\infty\).

Take \(m=m_n=1+\lfloor(\ln n)/h\rfloor\). Combining the coupling
bound \eqref{eq:transfer} of Lemma~\ref{lem:endpoint} with
\eqref{eq:boundary} gives the decomposition
\begin{equation}\label{eq:remainder}
  D_n=mq+T_m+Z_n,\qquad \sup_{n\ge1}\norm{Z_n}<\infty.
\end{equation}
Since \(\E T_m=0\) and \(0<mq-a\ln n\le q\), taking expectations
proves \eqref{eq:mean}. The error in the variance is controlled by
\[
  |\Cov(T_m,Z_n)|\le \sqrt{\Var(T_m)}\,\norm{Z_n}=O(\sqrt m).
\]
Thus \eqref{eq:linearity} gives the variance estimate \eqref{eq:variance},
\[
  \Var(D_n)=mv+O(\sqrt m)
           =\sigma^2\ln n+O(\sqrt{\ln n}).
\]
Finally \(mv/(\sigma^2\ln n)\to1\), and
\[
  \frac{Z_n+mq-a\ln n}{\sqrt{\sigma^2\ln n}}\longrightarrow 0
  \quad\text{in }L^2.
\]
Applying Slutsky's theorem to \eqref{eq:particleclt} and
\eqref{eq:remainder} yields \eqref{eq:clt}.
\end{proof}

\section{Finite-window approximations}\label{sec:windows}

For \(b\ge1\) set
\begin{align*}
 q_b&=\E A_0^{[b]},\\
 v_b&=q_b(1-q_b)+2\sum_{r=1}^b
       \left(\E[A_0^{[b]}A_r^{[b]}]-q_b^2\right).
\end{align*}
The largest level inspected by any factor is \(2b\). Thus the law of
the partition of \(\{0,\ldots,2b\}\) by common winners determines both
quantities.

\begin{proposition}\label{prop:windows}
For all integers \(b\ge1\),
\[
  \left|a-\frac{q_b}{h}\right|
  +\left|\sigma^2-\frac{v_b}{h}\right|\le C(1+b)e^{-cb}.
\]
\end{proposition}

\begin{proof}
We have \(|q_b-q|\le\eta_b\) by \eqref{eq:return}. By stationarity
a product \(A_0^{[b]}A_r^{[b]}\) differs from \(A_0A_r\) with
probability at most \(2\eta_b\), and \(|q_b^2-q^2|\le2\eta_b\).
Since \(x\mapsto x(1-x)\) is \(1\)-Lipschitz on \([0,1]\),
\[
  |q_b-q|+|v_b-v|
  \le (2+8b)\eta_b+2\sum_{r>b}|\gamma_r|
  \le C(1+b)e^{-cb}
\]
by Lemmas~\ref{lem:returns} and \ref{lem:mixing}. Division by \(h\)
proves the assertion and completes Theorem~\ref{thm:main}.
\end{proof}

\subsection*{Sampling the winner partition}

The finite window still contains infinitely many particles. Its winner
partition can nevertheless be sampled exactly with almost surely
finitely many paths. For a ceiling \(z\in\R\), let
\[
  \mathcal B_z=\left\{Y:\min_{0\le j\le 2b}Y(j)\le z\right\}.
\]
By Lemma~\ref{lem:stationary},
\(\nu(\mathcal B_z)\le(2b+1)e^z\). Partition \(\mathcal B_z\)
according to the first level \(j\) in the window where \(Y(j)\le z\).

For each \(j=0,\ldots,2b\), independently draw a Poisson process of
intensity \(e^x\,dx\) on \((-\infty,z]\) at level \(j\). Equivalently,
draw a Poisson count of mean \(e^z\) and use positions \(z+\ln U\)
with independent uniform \(U\) on \((0,1)\). From each position
generate the forward and backward walks of
Lemma~\ref{lem:stationary} to the two ends of the window. Reject the
path if \(Y(i)\le z\) for any \(0\le i<j\). By Poisson marking and
restriction, the accepted paths have the independent Poisson laws
on the pieces of the partition.

Start at \(z=0\) and increase the ceiling in unit steps. At each new
ceiling use fresh independent draws and also reject paths belonging
to \(\mathcal B_{z-1}\). This adds the independent Poisson restriction
to \(\mathcal B_z\setminus\mathcal B_{z-1}\). Retain the positions
of every accepted path at \emph{all} levels of the window, including
positions above the ceiling. Stop once every level has a position at
or below the completed ceiling. Every unseen path then lies above
all the current minima, so the resulting winner partition is exact.
By \eqref{eq:marginals} the probability of continuing past ceiling
\(z\) is at most \((2b+1)e^{-e^z}\), proving almost sure termination.

\bibliographystyle{plain}
\bibliography{refs}
\end{document}